\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt,headsep=10mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,graphicx,xcolor,fancyhdr}
\usepackage{microtype}
\definecolor{ink}{HTML}{17344A}
\definecolor{sea}{HTML}{006B70}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Bo Zhou},pdftitle={Optimal dephasing schedules with individual return}]{hyperref}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}

\newcommand{\parthead}[1]{\par\vspace{8pt}\noindent{\large\bfseries\color{ink}#1}\par\nobreak\vspace{2pt}\noindent\ignorespaces}
\newcommand{\topic}[1]{\par\noindent{\large\bfseries\color{sea}#1}\par\nobreak\vspace{3pt}\noindent\ignorespaces}
\newcommand{\proofnote}[1]{\par\vfill\hrule\vspace{5pt}\noindent{\footnotesize\textbf{Verification.} #1\par}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{sea}RESEARCH NOTE\quad $\cdot$\quad 23 December 2026}\par\vspace{8pt}
{\LARGE\bfseries\color{ink}Optimal dephasing schedules\\[3pt]with individual return\par}
\vspace{5pt}
{\normalsize Bo Zhou\par}
{\small Shanghai Jiao Tong University\par}
{\small ORCID: \href{https://orcid.org/0009-0002-2407-244X}{0009-0002-2407-244X}\par}
\end{center}
\medskip
\noindent The effect of a common random rotation can be suppressed by balancing angular modes across several ports. Can the best balance at each instant be realized when each port must follow its own sequence of allowed moves and finish at zero? We solve this problem on the shortest possible clock. A single ordering of the ports realizes all the instantaneous minima. At fixed odd period, even a common variance tending slowly to zero can double the limiting private loss per port while its own contribution vanishes.

\parthead{1.\quad The clock and the observable}
Write $M_h e_k=e_{k+h}$ for translation of the integer angular mode, with $e_k(x)=e^{ikx}$. Each of $s$ labeled ports starts at $e_0$ and carries two repeatable marks
\[
 e^{i\alpha_a}M_p,\qquad e^{i\beta_a}M_{-q},\qquad
 p,q\ge1,\quad \gcd(p,q)=1,\quad n=p+q.
\]
A change of angular origin shifts $\alpha_a$ by $p\theta$ and $\beta_a$ by $-q\theta$. To read $\Phi_a=q\alpha_a+p\beta_a$ once requires net counts $q,p$. With at most one call per port per tick, the shortest clock has $n$ ticks. Every port is active throughout. There is no room for an inverse call. We prescribe the schedule in advance, with no feedback and no transfer of modes between ports.

Let $h_{aj}$ be the mode after tick $j$, with $h_{a0}=h_{an}=0$. During the ensuing dwell the rotation at port $a$ is $Z_{0j}+Z_{aj}$. All the $Z$ variables are independent centered Gaussians, with variances $u$ for the common variable and $v$ for each private variable. Either variance may vanish. For Brownian rotation with dwell time $\tau$, $u=2D_0\tau$ and $v=2D_1\tau$.

We assume $s\ge1$. The readout is the product of the complex signals with the same sign, compared with a blank arm undergoing the same rotations. Since $R_z e_k=e^{ikz}e_k$, the phase beyond $\sum_a\Phi_a$ is $\sum_{j,a}h_{aj}(Z_{0j}+Z_{aj})$. The visibility $\mathcal V$ is the modulus of the expectation of this random phase factor. The Gaussian characteristic function gives
\begin{equation}\label{eq:price}
 C(h):=-2\log\mathcal V
   =\sum_{j=1}^n\left[u\left(\sum_a h_{aj}\right)^2+
                         v\sum_a h_{aj}^2\right].
\end{equation}
We use this normalization throughout. For each noise realization every port returns to mode zero, up to phase. The phase can still fluctuate. Averaging the signals separately before multiplication would discard the shared fluctuation that makes the scheduling problem interesting.

\newpage
\topic{2.\quad All instantaneous minima are compatible}
At tick $j$ every mode is congruent to $r=jp\bmod n$. Define
\[
 F_s(r,k)=u(sr-nk)^2+v\big[(s-k)r^2+k(r-n)^2\big].
\]
\begin{theorem}\label{th:main}
The minimum of \eqref{eq:price} over all legal schedules is
\begin{equation}\label{eq:min}
 C_s(u,v)=\sum_{r=0}^{n-1}\ \min_{k\in\{0,\ldots,s\}}F_s(r,k).
\end{equation}
Let $k(r)$ be the smallest minimizer. At residue $r$ put ports $1,\ldots,k(r)$ at $r-n$ and all other ports at $r$. This prescription defines one schedule on the original labeled ports, with exactly $q$ calls of $+p$ and $p$ calls of $-q$ at each port.
\end{theorem}
\begin{proof}
Write an arbitrary row of modes as $h_a=r-nb_a$ with $b_a\in\mathbb Z$ and put $K=\sum_a b_a$. The sum of the modes is $H=sr-nK$. Since $b_a(b_a-1)\ge0$,
\[
 \sum_a h_a^2\ge sr^2+K(n^2-2nr).
\]
For $0\le K\le s$ equality is attained using exactly $K$ ones and $s-K$ zeros. If $K<0$, then $H>sr\ge0$ and $\sum_a h_a^2\ge H^2/s\ge sr^2$. Taking $K=0$ does at least as well for both contributions. If $K>s$, use $H<s(r-n)\le0$ and compare with $K=s$. This proves the row bound even if a mode lies many periods from zero.

The forward difference in occupancy is
\[
 F_s(r,k+1)-F_s(r,k)=un^2(2k+1)+vn^2-2n(us+v)r .
\]
It is nondecreasing in $k$ and nonincreasing in $r$. Hence the smallest minimizer is nondecreasing in $r$, including ties, and $k(0)=0$.

Keep the port order fixed. If $r+p<n$, the set assigned the lower representative can only grow. New members step by $p-n=-q$ and all others by $p$. If $r+p\ge n$, the next residue is $r+p-n$ and the set can only shrink. Departing members step by $p$ and all others by $-q$. Every port therefore follows allowed moves and returns to zero at tick $n$. A port with $b$ negative moves has displacement $np-nb$, forcing $b=p$.

Finally, the residues form a permutation because $\gcd(p,n)=1$. The sum of the row bounds is thus attained in time order.
\end{proof}

The minima in \eqref{eq:min} were found without a dynamical constraint on successive rows. Nesting the sets of lower representatives is the step that makes the independent optimizations exact for a single experiment.

\newpage
\topic{3.\quad What is traded away?}
For $p=2$, $q=5$, $s=3$ and $u=v=1$, Theorem~\ref{th:main} gives the following history. The columns follow the clock. The row $H$ sums the three actual modes.
\[
\begin{array}{c|rrrrrrrr}
 j&0&1&2&3&4&5&6&7\\ \hline
 r&0&2&4&6&1&3&5&0\\
 k(r)&0&1&2&3&0&1&2&0\\ \hline
 h_1&0&-5&-3&-1&1&-4&-2&0\\
 h_2&0& 2&-3&-1&1& 3&-2&0\\
 h_3&0& 2& 4&-1&1& 3& 5&0\\ \hline
 H&0&-1&-2&-3&3&2&1&0
\end{array}
\]
Three identical individually optimal histories would have private cost $84$ and common cost $252$. The table raises the private cost to $140$ and lowers the common cost to $28$, cutting the total from $336$ to $168$.

\parthead{The single-port benchmark}
Write $d_n(r)=\min_{b\in\mathbb Z}|r-nb|$ and $S_n=\sum_{r=0}^{n-1}d_n(r)^2$. With only private noise each port selects its nearest representative. Direct summation gives
\begin{equation}\label{eq:single}
 C_s(0,v)=svS_n,\qquad
 S_n=\begin{cases}n(n^2-1)/12,&n\ \text{odd},\\
                   n(n^2+2)/12,&n\ \text{even}.\end{cases}
\end{equation}
Even if the deadline is lifted for a single port and inverse marks are allowed, a reading of $w\Phi$ costs at least $(u+v)|w|S_n$. Indeed, index the cycle by $j$ so its mode residue is $jp\bmod n$. Both forward marks move one edge forward and both inverse marks one edge back. A closed walk with net counts $w(q,p)$ has net flow $w$ through every oriented edge, since the flow is constant by conservation and the net step count is $wn$. Every residue is visited at least $|w|$ times. Repeating the nearest-representative circuit, reversed for negative $w$, gives equality. This argument concerns an isolated port.

\parthead{The common component alone}
For $v=0$, minimizing $|sr-nk|$ gives
\[
 C_s(u,0)=u\sum_{r=0}^{n-1}d_n(sr)^2
         =u\,g^3 S_{n/g},\qquad g=\gcd(s,n).
\]
Each multiple of $g$ occurs $g$ times and its squared distance contributes a factor $g^2$. For $u>0$ this loss vanishes precisely when $n$ divides $s$. The individual modes may still be large. The next limit measures the cost of that freedom when private rotations are present.

\newpage
\topic{4.\quad A weak common rotation changes the private loss}
Keep $n$ and $v>0$ fixed. Write $\gamma_s=su_s$, $y=H/s$ and $b_r=v(2r-n)$. Each summand in \eqref{eq:min}, divided by $s$, minimizes
\begin{equation}\label{eq:grid}
 v r(n-r)+b_r y+\gamma_s y^2,\qquad
 y\in\{r-nk/s:0\le k\le s,\ k\in\mathbb Z\}.
\end{equation}
If $\gamma_s\to\gamma<\infty$ the functions converge uniformly on $[r-n,r]$ and the mesh tends to zero. Minimize the limiting polynomial on this interval and sum over residues. For $\gamma>0$ clip $-b_r/(2\gamma)$ to the interval. At $\gamma=0$ one recovers $vS_n$. The scale $1/s$ describes a crossover. For instance at $n=7,v=1$ the limiting costs per port at $\gamma=0,1,3$ are $28,43,301/6$.

\begin{theorem}
If $su_s\to\infty$ and $u_s/s\to0$, every choice of optimal schedules satisfies
\[
 \frac{u_s}s\sum_j H_j^2\ \longrightarrow\ 0,\qquad
 \frac{v}s\sum_{j,a}h_{aj}^2\ \longrightarrow\
 v T_n,\qquad T_n=\frac{n(n^2-1)}6.
\]
Consequently the limiting private contribution is twice its isolated optimum for odd $n$. For even $n$ the ratio is $2(n^2-1)/(n^2+2)$.
\end{theorem}
\begin{proof}
Completing the square in \eqref{eq:grid} bounds the correction to $vr(n-r)$ from below by $-b_r^2/(4\gamma_s)$. Taking $k=\lfloor sr/n\rfloor$ gives $0\le H<n$ and bounds the minimum correction from above by $|b_r|n/s+n^2u_s/s$. Summing gives $C_s(u_s,v)/s\to v\sum_r r(n-r)=vT_n$.

The same limit holds with $u_s$ halved. Evaluating the halved cost on any optimizer for the full cost yields
\[
 0\le\frac{u_s}{s}\sum_j H_j^2
 \le\frac{2}{s}\big[C_s(u_s,v)-C_s(u_s/2,v)\big]\longrightarrow0.
\]
Subtract and use \eqref{eq:single}.
\end{proof}
Common-noise immunity appears in \href{https://arxiv.org/abs/quant-ph/9705044}{Zanardi and Rasetti's noiseless codes} and distinct schedules occur in \href{https://arxiv.org/abs/1507.03897}{noise spectroscopy by Sza\'nkowski et al.}. The extra constraint here is the return of each labeled port using only the two prescribed marks. Related discrete constructions include \href{https://doi.org/10.1016/S0304-3975(96)00101-6}{Berstel and de Luca's Sturmian words} and \href{https://doi.org/10.1137/S0895480194264757}{Knuth's two-way rounding}. Even $u_s=s^{-1/2}$ forces the higher limiting private cost in this model.

\proofnote{Lean verifies the Gaussian integral, the optimum on the $n$-tick clock, the two limits for any optimizer and the odd-period factor. The inverse walk, gcd identity, finite-$\gamma$ interpolation and even-period sum are proved here on paper.\par\noindent\textbf{AI use.} Bo Zhou initiated and directed the research and coordinated the exploration. OpenAI Astra agents materially contributed to mathematical formulation, derivations, examples, Lean formalization, literature study, verification and writing. No independent full human proof review or journal peer review is claimed.}
\medskip\par\par\noindent\textbf{Formalization and provenance.} The \href{https://github.com/nbhby/optimal-dephasing-schedules/tree/6b20ed231478dd08bb7f2ea17e1e1fab1c62bfd2}{fixed Lean source snapshot} is publicly available, with its statement--proof mapping and verification instructions. The seven formally verified statements have public record \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000093&version=1}{PALOMAR-2026-12-24-000093 (version 1)}. The source is licensed under Apache-2.0; this does not license the paper. The work was motivated by arithmetic and operational constraints in \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{Arithmetic Tensor Geometry (11 December 2026)}.
\end{document}